\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={The Log-Determinant Deficit of Random Subframes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\begin{document}
\title[Log-determinants of random subframes]{The Log-Determinant Deficit of Random Subframes}
\author{Luca Blanchi}
\date{December 27, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Choose $k$ of $n$ unit vectors in dimension $m$ uniformly without replacement.
We determine, up to an absolute additive constant, the smallest possible
gap between the mean log determinant of the smaller Gram matrix and
the upper bound from Cauchy--Binet and Jensen's inequality.
For $m/n$ bounded away from zero and one, the minimum is
$\beta^{-1}\log(n/(1+|k-m|))+O(1)$, with $\beta=1$ over the reals
and $\beta=2$ over the complex numbers. Every minimizer at $k=m$ is
tight and comes within a constant of the minimum for all sample sizes
simultaneously. The square case also determines the worst-case gap
to the symmetric capacity bound over all exchangeable power distributions.
The proof tracks a truncated fourth moment under successive random
projections and yields a sharp correction for the expected logarithm of a diagonal
entry of the inverse Gram matrix near square sampling.
\end{abstract}
\maketitle

\section{The cost of sampling a basis}

Let $F$ have $n$ unit columns in $\mathbb K^m$, where $1\le m<n$ and
$\mathbb K=\R$ or $\mathbb C$. Write $F_J$ for the columns indexed by $J$. At sample size $m$ the squared volumes
$|\det F_J|^2$ sum to $\det FF^*\le(n/m)^m$.
A tight frame attains this bound. To maximize the geometric mean one
must also make the volumes as nearly equal as possible. We measure the
loss on a logarithmic scale and ask how it changes as the sample size
passes through $m$.

For a uniform $k$-subset $J$ of $\{1,\ldots,n\}$ put
\[
 G_J=\begin{cases}
 F_J^*F_J,& k\le m,\\
 F_JF_J^*,& k>m.
 \end{cases}
\]
Write $L=\min(k,m)$, $M=\max(k,m)$ and set
\[
 b_k=(n/m)^L\binom ML\bigg/\binom nL,\qquad
 D_k(F)=\log b_k-\E\log\det G_J .
\]
Logarithms are natural, $D_0=0$, and any singular Gram matrix gives infinite
deficit. For $k\le m$ the sum of the determinants is the $k$th elementary
symmetric function of the eigenvalues of $FF^*$. For $k\ge m$ each
squared maximal minor occurs $\binom{n-m}{k-m}$ times in the sum.
Thus $\E\det G_J\le b_k$ by Maclaurin's inequality, and $D_k\ge0$.

Let $\beta=\dim_{\R}\mathbb K$ and define
\[
 T_k=\frac1\beta\log\left(1+
 \frac{L(n-M)}{(n+1)(M-L+1)}\right),\qquad R(m,n)=\min_F D_m(F).
\]
The minimum is taken over unit column matrices. It exists by compactness and lower semicontinuity. A Vandermonde
matrix with distinct real nodes and normalized columns has finite deficit.

\begin{theorem}\label{profile}
There is an absolute constant $C$ such that for every $F$ and $0\le k\le n$,
\[
 T_k-C\le D_k(F)\le T_k+C+D_m(F)-R(m,n).
\]
In particular $\min_F D_k(F)=T_k+O(1)$ uniformly, and a single minimizer
at $m$ attains this estimate for all $k$.
\end{theorem}

For example, if $m/n\to\gamma\in(0,1)$ and $|k-m|$ is of order $n^\alpha$
with $0\le\alpha<1$, the loss is at least
$(1-\alpha)\log n/\beta-O(1)$ and this is sharp. When $|k-m|$ is of
order $n$ the theorem only bounds the optimal loss by a constant.

For $k\ge m$, Jiang and Xu \cite[Theorem 1.1 and Sections 2--3]{JX}
determined the optimal limiting log determinant per dimension in the
fixed-size problem of Haikin, Gavish, Mixon and Zamir \cite[Section 11]{H}.
Their Haar comparison already gives an $O(\log n)$ error for the
expected log determinant of the Gram matrix of a Haar block before
column normalization. Division
by $m$ removes errors of this order. We show that a logarithmic loss
near $k=m$ is unavoidable for every frame and determine its leading
coefficient on both sides of $m$.

We start from their projected Welch bound for inverse Grams. It gives convexity of $D_k$
up to $m$. We estimate how much curvature must accumulate as the
residual dimension decreases. Even if one projection leaves nearly equal
pairwise angles, subsequent projections force a fourth-moment contribution.

\section{Successive projections}

Suppose first that every $m$ columns are independent and put $q=n-m$.
Delete columns one at a time, each chosen uniformly among those remaining.
At each step project the survivors onto the orthogonal complement of
the deleted direction and normalize them. At dimension $r$ the $N=q+r$
remaining directions $v_i$ are the normalized projections off the span of
the first $m-r$ deleted columns. Use brackets for the average over distinct
ordered indices at the current stage and $\E$ for the average over its history.

Put $p_{ij}=v_i^*v_j$, $z_{ij}=|p_{ij}|^2$, and write
\[
 A=N^{-1}\sum_i v_i v_i^*,\quad \Delta=A-I/r,\quad
 w=\frac{N-r}{r(N-1)},\quad e=\langle z_{ij}\rangle-w,\quad
 M_4=\langle z_{ij}^2\rangle .
\]
Expanding $\tr A^2$ gives the Welch bound \cite{W} in the form
$\tr\Delta^2=(1-1/N)e$. In particular $e\ge0$ and
$\|A\|\le1/r+\sqrt e$ in operator norm.

For $f(x)=-\log(1-x)$ and $2\le r\le m$ set
\begin{equation}\label{curv}
\begin{aligned}
 d_r&=D_{m-r+2}-2D_{m-r+1}+D_{m-r}\\
    &=\E\langle f(z_{ij})\rangle-f(w)
      \ge \E(e+M_4/2)-w^2/2 .
\end{aligned}
\end{equation}
Indeed, by Gram--Schmidt each log determinant increment is a mean log
squared distance. Projecting off $v_j$ multiplies the squared distance for
$i$ by $1-z_{ij}$, and the corresponding ratio of successive $b$-ratios
is $1-w$. Each power in the series for $f$ contributes a nonnegative
difference by Jensen. In particular $d_r\ge0$. Since $D_0=D_1=0$,
\begin{equation}\label{inc}
 I_h:=D_{m-h+1}-D_{m-h}=\sum_{r=h+1}^m d_r,\qquad 1\le h\le m .
\end{equation}

\subsection{Growth of the fourth moment}

Large inner products make a direct expansion after projection unreliable.
We extend the fourth power by its tangent beyond a cutoff. For each rank let
\[
 u_r=\min(r,N/r),\quad \delta=1/100,\quad B=u_r^\delta,\quad
 \tau=B^3/\sqrt r,\qquad K=1+r^2(e+M_4).
\]
Define
\[
 \phi_\tau(x)=\begin{cases}x^4,&0\le x\le\tau,\\
 4\tau^3x-3\tau^4,&x>\tau,\end{cases}
 \qquad V_r=\E\langle\phi_\tau(|p_{ij}|)\rangle .
\]
Thus $0\le V_r\le\E M_4$. Throughout, $C$ denotes an absolute constant
which may change from line to line.

\begin{lemma}\label{drift}
For $3\le r\le m$,
\[
 V_{r-1}-V_r\ge\frac{c-Cu_r^{-\delta}\E K}{r^3},
 \qquad c=\begin{cases}6,&\mathbb K=\R,\\4,&\mathbb K=\mathbb C.\end{cases}
\]
\end{lemma}

\begin{proof}
Condition on the current directions. The cutoff increases as $r$ decreases,
since $\tau^2=\min(r^{6\delta-1},(1+q/r)^{6\delta}/r)$.
As $\phi_\tau$ increases with $\tau$, it suffices to keep the current
function $\phi=\phi_\tau$ after deleting a uniform index $k$.

\smallskip\noindent\emph{Expansion.}
For distinct $i,j,k$ put $p=p_{ij}$, $d=p_{ik}p_{kj}$,
$b=z_{ik}$, $b'=z_{jk}$ and $D=\sqrt{(1-b)(1-b')}$.
The new inner product is $(p-d)/D$. Convexity, $1-D\ge(b+b')/2$
and the $16\tau^3$ Lipschitz bound for $x\phi'(x)$ give
\[
 \phi(|p-d|/D)-\phi(|p-d|)
 \ge\tfrac12(b+b')\big[|p|\phi'(|p|)-16\tau^3|d|\big].
\]
For $\phi(|p-d|)-\phi(|p|)$ use the tangent plane at $p$.
On triples with all three moduli at most $\tau/2$, called small triples,
$|p-d|\le\tau$ since $\tau\le1$. On these triples the quartic expansion
also gives the nonnegative quadratic term
\[
 Q=2|p|^2|d|^2+4(\Re(\bar p d))^2
   =4z_{ij}bb'+2\Re(\bar p^2d^2)
\]
with a loss of at most $4|p||d|^3\le4\tau^7$. The total increase is at least
\begin{equation}\label{expand}
 \phi'(|p|)\Re\left[\frac{\bar p}{|p|}
       \left(\frac{b+b'}2p-d\right)\right]
 +\mathbf{1}_{\mathrm{small}}Q-8\tau^3(b+b')|d|-4\tau^7 ,
\end{equation}
where the first term vanishes at $p=0$.

\smallskip\noindent\emph{Cancellation.}
Write $\Delta_{ij}=v_i^*\Delta v_j$. Summing first over $k\ne i,j$,
the average of $(b+b')p/2-d$ is
\[
 \frac N{N-2}\left(\frac{\Delta_{ii}+\Delta_{jj}}2p-\Delta_{ij}\right)
 +\frac{1-z_{ij}}{N-2}p .
\]
The last summand makes a nonnegative contribution. The mean of
$|\Delta_{ij}|^2$ over all pairs including repetitions is
$\tr(A\Delta A\Delta)\le\|A\|^2e$. The mean of $|\Delta_{ii}|^2$
is at most $\tr(A\Delta^2)\le\|A\|e$, and
$\langle z_{ij}\rangle\le\|A\|$. Cauchy--Schwarz therefore bounds
the first term of \eqref{expand} in mean from below by
$-C\tau^3\|A\|\sqrt e$.
For fixed $k$ the mean of $bb'$ is at most $C\|A\|^2$ by the row sum
bound $\sum_i z_{ik}\le N\|A\|$. Thus
$\langle(b+b')|d|\rangle\le C\sqrt{M_4}\|A\|$.
The total error is bounded by
\[
 C\big[\tau^3\|A\|(\sqrt e+\sqrt{M_4})+\tau^7\big]
 \le C\frac{B^9 K+B^{21}}{r^{7/2}}\le C\frac{K}{Br^3},
\]
using $\|A\|\le(1+\sqrt K)/r$ and $B\le r^{1/100}$.

\smallskip\noindent\emph{The quadratic term.}
If $K>B$, nonnegativity of $Q$ suffices after increasing $C$.
Otherwise retain vertices $i$ with
$N^{-1}\sum_{j\ne i}z_{ij}^2\le B^3/r^2$. At most $N/B^2$ are lost.
Let $Z,T$ have off-diagonal entries $z_{ij},p_{ij}^2$ respectively
on retained pairs and zero elsewhere, including the diagonal.
Adding the identity on the retained indices gives Gram matrices of
$v_i\otimes\bar v_i$ and $v_i\otimes v_i$. Thus both spectra lie in
$[-1,\infty)$ and both sums of squared eigenvalues are at most $N^2 M_4$.

The Rayleigh quotient of $Z/N$ at the constant vector is at least
$\tr A^2-1/N-2\|A\|/B^2$ by the row sum bound. Since a negative eigenvalue
costs at most its square in the cubic trace,
\[
 \frac{\tr Z^3}{N^3}\ge
 (1/r-1/N-2\|A\|/B^2)_+^3-M_4/N,\qquad
 \frac{\tr T^3}{N^3}\ge-M_4/N .
\]
Summing $Q$ over retained triples gives $4\tr Z^3+2\tr T^3$.
In the real case $T=Z$, so all six copies of $\tr Z^3$ contribute.
In the complex case the phases in $T$ may cancel. We retain the four
copies from $Z$ and bound only the negative contribution from $T$.
As $r/N\le B^{-100}$,
$M_4\le B/r^2$ and $\|A\|\le(1+\sqrt B)/r$, the sum divided by $N^3$
is at least $(c-C/B)/r^3$.

Finally $Q\le6z_{ij}bb'$. On a retained pair the mean of $bb'$ over
$k\ne i,j$ is at most $CB^3/r^2$ by Cauchy--Schwarz on the two rows.
The mean of $z_{ij}$ restricted to $z_{ij}>\tau^2/4$, counting other
entries as zero, is at most $4M_4/\tau^2$. Removing triples with any
of the three edges too large therefore costs at most $CB^{-2}/r^3$.
Dividing the remaining sum by the number of distinct ordered triples
instead of $N^3$ can only increase it. Averaging over the history proves
the lemma.
\end{proof}

\section{A uniform bound for all sample sizes}

\subsection{Summing the increments}
Let $s=\min(m,q)$ and $t_h=T_{m-h+1}-T_{m-h}$.
The useful estimate is one-sided. The sum of the shortfalls of $I_h$
below $t_h$ is bounded even when $T_m$ diverges.

\begin{lemma}\label{short}
With the notation of \eqref{inc},
$\sum_{h=1}^m(t_h-I_h)_+\le C$.
\end{lemma}
\begin{proof}
Fix a sufficiently large absolute $A_0$, then an integer
$R_0>(2A_0)^{1/\delta}$. Put $R=\min(m,\lfloor q/R_0\rfloor)$.
For $R_0\le h<R$ take
\[
 a_j=1-A_0u_j^{-\delta},\qquad W_r=\sum_{j=h+1}^{r-1}a_j,
 \qquad h<j,r\le R .
\]
Here $a_j\ge1/2$ and $0\le W_r\le r$. With all sums over $h<r\le R$,
\[
 \sum a_r V_r=\sum W_r(V_{r-1}-V_r)+(W_R+a_R)V_R .
\]
Use \eqref{curv} in \eqref{inc}, discarding ranks above $R$. Allocate
$a_r/2$ of the coefficient of $\E M_4$ to this identity, using
$V_r\le\E M_4$. By Lemma~\ref{drift} the error involving $e,M_4$
at each rank is at most
$C u_r^{-\delta}\E(e+M_4)$ since $W_r\le r$.
This is absorbed by $\E e+(1-a_r)\E M_4/2$ by our choices of constants.
As $w\le1/r$, this gives
\[
 I_h\ge\frac c2\sum\frac{W_r}{r^3}
       -\frac12\sum\frac1{r^2}-C\sum\frac{u_r^{-\delta}}{r^2}.
\]
Replacing $W_r$ by $r-h-1$ costs at most a constant times the last
sum, by reversing summation and using $\sum_{r>j}r^{-3}\le j^{-2}$.
Integral comparison gives
$\sum(r-h-1)/r^3=1/(2h)+O(h^{-2}+1/R)$.
Since $u_r^{-\delta}\le r^{-\delta}+(r/q)^\delta$ and
$c/4-1/2=1/\beta$, we obtain
\begin{equation}\label{summed}
 I_h\ge\frac1{\beta h}
 -C\left(h^{-1-\delta}+q^{-\delta}h^{\delta-1}+1/s\right).
\end{equation}
The errors sum to $O(1)$ as $R\le s$. Now
\[
 T_{m-h+1}=\frac1\beta\log\frac{(m+1)(q+h)}{(n+1)h},
 \qquad 0\le t_h\le\frac1{\beta h}.
\]
For $h<R_0$ use $I_h\ge0$. For $h\ge\max(1,R)$ the sum of $t_h$
telescopes to a bounded quantity since $s/\max(1,R)\le2R_0$.
\end{proof}

\subsection{A comparison frame}
Let $U$ be the first $m$ rows of a Haar orthogonal or unitary matrix
of order $n$, and normalize its columns to obtain $F$. Put $a=\beta/2$,
$g(j)=\log(aj)-\psi(aj)$ and $H(j)=\sum_{i=1}^j g(i)$, where $\psi$
is the logarithmic derivative of the gamma function. Then for $k\le m$,
\begin{equation}\label{haar}
 \E_F D_k=H(m)-H(m-k)-H(n)+H(n-k)+k[g(n)-g(m)] .
\end{equation}
Indeed, for fixed $J$ orthonormalize $k$ independent standard Gaussian
columns of length $n$ and keep the first $m$ rows. The Gram determinant
of $U_J$ is distributed as the ratio of the Gaussian Gram determinants
in dimensions $m$ and $n$. In dimension $d$ the successive squared
distances have gamma laws of shapes $a(d-i+1)$, $1\le i\le k$, with a
common scale. Taking log expectations gives
$\sum_{i=1}^k[\psi(a(m-i+1))-\psi(a(n-i+1))]$ for the log ratio.
Column normalization subtracts $k[\psi(am)-\psi(an)]$.
This proves \eqref{haar}. The digamma expansion gives
$g(j)=1/(\beta j)+O(j^{-2})$, so $\E_F D_m=T_m+O(1)$.

\subsection{Complementary samples}
\begin{proof}[Proof of Theorem~\ref{profile}]
First assume $D_m<\infty$. Summing Lemma~\ref{short} over either
part of the interval cut at $k\le m$ gives
\[
 D_k\ge T_k-C,\qquad D_m-D_k\ge T_m-T_k-C.
\]
Together with \eqref{haar} this proves the theorem up to $m$ and
$R(m,n)=T_m+O(1)$.

For $k\ge m$ let $V$ have orthonormal rows spanning the orthogonal
complement of the row space of $F$. Write $s_i=\|V_i\|^2$ for the
squared column norms and normalize the columns to obtain $H$.
For $\ell=n-k$, Sylvester's determinant identity gives
\[
 \frac{\det(F_JF_J^*)}{\det(FF^*)}
 =\det(I-F_{J^c}^*(FF^*)^{-1}F_{J^c})
 =\det(V_{J^c}^*V_{J^c}).
\]
In particular $s_i>0$ since every $q$ columns of $V$ are independent.
As $\binom km/\binom nm=\binom q\ell/\binom n\ell$,
\[
 D_k(F)=D_\ell(H)+A+\ell B,
\]
where
\[
 A=m\log(n/m)-\log\det FF^*,\quad
 B=\log(q/n)-n^{-1}\sum_i\log s_i .
\]
Both penalties are nonnegative by the arithmetic-geometric mean
inequality. The reference $T_\ell$ in dimension $q$ equals $T_k$
in dimension $m$. Applying the preceding bounds to $H$ now gives the
lower bound and, by subtraction at $m$,
\[
 D_m(F)-D_k(F)=D_q(H)-D_\ell(H)+(q-\ell)B\ge T_m-T_k-C.
\]
Finally frames with all maximal minors nonzero are dense among unit
column matrices, by perturbation and normalization. At each finite
$D_k$ this functional is continuous, so the lower bound extends to all
frames. The upper bound is vacuous if $D_m$ is infinite.
\end{proof}

In fact every minimizer at $m$ is tight. The identity at $k=m$ gives
$R(m,n)\ge R(q,n)$, hence equality by symmetry. Thus $A=0$ at a
minimizer, forcing $FF^*=(n/m)I$.

The proof also controls the variation of the error. For finite $D_m$
write $E_k=D_k-T_k$. Lemma~\ref{short} bounds the sum of the negative
parts of the increments from $0$ to $m$. The same holds from $n$ down
to $m$, since in this direction the complementary increments gain $B\ge0$.
Adding twice these negative parts to the two net increases gives
\[
 \sum_{k=1}^n|E_k-E_{k-1}|
 \le 2E_m-E_n+C\le 2(D_m-R(m,n))+C',
\]
as $E_n=A\ge0$.

\section{Consequences}

\subsection{Approximation by projection determinantal processes}
Let $U$ be uniform on the $m$-subsets of $\{1,\ldots,n\}$. A rank-$m$
orthogonal projection $P$ defines the probability law
$\pi_P(J)=\det P_J$, where $P_J$ is the principal submatrix on $J$.
In the real case minimizing the Kullback--Leibler divergence below
is the likelihood problem on the squared Grassmannian with each
subset observed once \cite[Section 4]{DFRS}. See also \cite{Fr}.
Over either field,
\[
 \min_P D_{\mathrm{KL}}(U\Vert\pi_P)=R(m,n)
 =\frac1\beta\log\left(1+\frac{m(n-m)}{n+1}\right)+O(1).
\]
Indeed, write $P=V^*V$ with $VV^*=I_m$. If the divergence is finite,
all maximal minors are nonzero. Normalize the columns of $V$ to form $F$.
Since each index occurs with probability $m/n$,
\[
 D_{\mathrm{KL}}(U\Vert\pi_P)
 =D_m(F)-\frac mn\sum_{i=1}^n\log\frac{nP_{ii}}m
 \ge D_m(F)
\]
by concavity of the logarithm. Conversely, for a minimizer $F$ at $m$,
tightness gives $V=\sqrt{m/n}\,F$ with orthonormal rows and equality
in the display.

\subsection{Exchangeable powers}
Let $X=(X_1,\ldots,X_n)$ be nonnegative and exchangeable with
$\E\log(1+X_1)<\infty$. Write $e_j$ for the elementary symmetric
polynomials, $e_0=1$, and put
\[
 B_X=\E\log\sum_{j=0}^m b_j e_j(X),\qquad
 C_X(F)=\E\log\det(I+F\operatorname{diag}(X)F^*).
\]
The following identity concerns the gap to the symmetric upper bound
$B_X$. It does not require the entries of $X$ to be independent.

\begin{proposition}
For every $F$, $C_X(F)\le B_X$ and $\sup_X(B_X-C_X(F))=D_m(F)$.
Hence the minimum worst-case gap is $T_m+O(1)$.
\end{proposition}
\begin{proof}
Fix the powers and permute them uniformly. The determinant expands
as a sum of square-free monomials with coefficients $\det G_J$ for
$|J|\le m$. Jensen's inequality and $\E_J\det G_J\le b_j$ give the
upper bound after averaging. If $D_m$ is finite, convexity of the
logarithm of a sum of exponentials in the log coefficients gives
\[
 C_X(F)\ge\E\log\sum_{j=0}^m b_j e^{-D_j}e_j(X)\ge B_X-D_m
\]
by \eqref{inc}. Zero monomials may be omitted. For the reverse inequality
choose exactly $m$ coordinates uniformly and give them a common power
$t$, setting the rest to zero. As $t\to\infty$ the leading coefficients
give $D_m$, with infinite gap in the limit if any sample has rank below $m$.
\end{proof}

\subsection{Diagonal entries of the inverse}
For $1\le k\le m$ choose $i$ uniformly in $J$ and put
$L_k(F)=\E\log (G_J^{-1})_{ii}$, with infinite cost for a singular sample.
Here the logarithm is taken before averaging over the diagonal.
In particular it bounds $\E\log(\tr G_J^{-1}/k)$ from below.

\begin{proposition}
Let $1\le k\le m$, $h=m-k+1$ and $s=\min(m,n-m)$. As $s\to\infty$, uniformly in $k\le m$,
\[
 \inf_F L_k(F)-\log\frac{m(q+h)}{nh}=g(h)+o(1).
\]
If $h\to\infty$ and $h=o(s)$, the left side is asymptotic to $1/(\beta h)$.
\end{proposition}
\begin{proof}
By the cofactor formula the difference before taking the infimum
equals $I_h$ whenever $D_k$ is finite. We may again work with all
maximal minors nonzero by density. The Haar average in \eqref{haar}
gives $\E_F I_h=g(h)-g(q+h)+g(n)-g(m)$.
For $h\to\infty$ use positivity for the additive estimate and
\eqref{summed} for the equivalent when $h=o(s)$.

Fix $h$ and $r>h$. For each positive integer $j$ the mean of $z_{il}^j$
over all pairs with replacement equals the squared Frobenius norm of
$N^{-1}\sum_i(v_iv_i^*)^{\otimes j}$. Averaging this tensor over
rotations or unitaries can only decrease that norm. The resulting squared
norm is the $j$th moment of the squared inner product of independent
uniform directions, a beta variable with parameters $a,a(r-1)$ by
Gaussian normalization. Excluding equal indices costs at most $1/(N-1)$
in each moment. Truncate the series in \eqref{curv} at fixed order,
using nonnegativity term by term. Let $s\to\infty$ and then let the
order tend to infinity. Since $w\to1/r$, the beta integral yields
\[
 \liminf d_r\ge\psi(ar)-\psi(a(r-1))-\log(r/(r-1))
 =g(r-1)-g(r).
\]
Sum over $h<r\le R$ and then let $R\to\infty$ in \eqref{inc}.
This gives $g(h)$ and proves uniformity since every sequence of $h$
has a constant or divergent subsequence.
\end{proof}

\end{document}